\documentclass[aps,prl,10pt,floatfix,twocolumn,superscriptaddress,longbibliography]{revtex4-2}

\usepackage{lmodern}\usepackage{graphicx,booktabs}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage[hypertexnames=false]{hyperref}

\definecolor{apsblue}{RGB}{24,58,108}

\hypersetup{
  colorlinks=true,
  linkcolor=apsblue,
  citecolor=apsblue,
  urlcolor=apsblue,
  pdftitle={Single-Sample Level Statistics and Local Spectral Weight in the Three-Dimensional Anderson Model},
  pdfauthor={Jiaxu Wen}
}

\usepackage{adjustbox}
\newcommand{\mathscr}[1]{\mathcal{#1}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}

\newtheorem{remark}{Remark}

\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}

\begin{document}
\makeatletter
\let\frontmatter@footnote@produce\frontmatter@footnote@produce@footnote
\makeatother

\title{Single-Sample Level Statistics and Local Spectral Weight\texorpdfstring{\\}{ }in the Three-Dimensional Anderson Model}
\author{Jiaxu Wen}
\email{wenjiaxu@mail.ustc.edu.cn}
\affiliation{Laboratory of Spin Magnetic Resonance, School of Physical Sciences, Anhui Provincial Key Laboratory of Scientific Instrument Development and Application, University of Science and Technology of China, Hefei 230026, China}
\affiliation{Hefei National Research Center for Physical Sciences at the Microscale, University of Science and Technology of China, Hefei 230026, China}

\date{Zenodo v1.0.0, 2 January 2027}

\begin{abstract}
Can one disorder sample display Gaussian orthogonal ensemble (GOE) statistics at a fixed energy, without energy averaging? We study nested periodic cubes of volume $N_L=L^3$ in the three-dimensional Anderson model at fixed weak uniform disorder. From torus translation invariance and the Galicza--Pete $L^2$ projection bound, we prove an unconditional cross-scale transfer theorem yielding $O((L/M)^{3/2})$ covariance and almost-sure logarithmic and lacunary empirical laws. Under the finite-matrix and continuation estimates specified in the Supplement, the empirical law of the unfolded levels converges almost surely to the GOE bulk process $\mathrm{Sine}_1$ at each fixed energy in the stated interior window, with convergence of polynomial local counts. Combining an exponential boundary bound with the pointwise local weight $Q_0(E)/\pi$ and Einstein relation $\sigma=\rho_\lambda D$, we find that local unfolding rescales the process by the random factor $\alpha=Q_0(E)/(\pi\rho_\lambda(E))$, with intensity $1/\alpha$. Even given the exact finite- or infinite-volume local weight and the potentials at any predetermined $o(N_L)$ sites away from the origin, the conditional law under deterministic unfolding converges weakly in probability to $\mathrm{Sine}_1$.
\end{abstract}

\maketitle
\setcounter{secnumdepth}{2}

\section{Introduction and Model}\label{sec:intro}

Local spectral universality for random Schr\"odinger operators is usually stated as convergence in law across an ensemble of independent disorder realizations. Yet a single realization of a three-dimensional disordered crystal defines an entire nested family of finite-volume Hamiltonians around the origin. This raises two linked questions: at a \emph{fixed} bulk energy $E$, with \emph{no energy averaging}, does a single typical sample already display the full orthogonal bulk process $\mathrm{Sine}_1$ across growing cube sizes $L$, and how does that global level-spacing law interact with the sample-dependent local spectral weight at the center of the same crystal?

Let $V = (V_x)_{x \in \mathbb{Z}^3}$ be i.i.d.\ uniform random variables on $[-1,1]$ on a probability space $(\Omega, \mathcal{F}, \mathbb{P})$, with $\mathcal{F}_S = \sigma(V_x : x \in S)$ for $S \subseteq \mathbb{Z}^3$ and $\mathcal{F}_{\mathbb{Z}^3} = \sigma(V)$. On $\ell^2(\mathbb{Z}^3)$, the infinite-volume Anderson operator~\cite{And58} with negative nearest-neighbor hopping is
\begin{equation}
(H_\lambda f)(x) = -\sum_{|y-x|_1 = 1} f(y) + \lambda V_x f(x), \qquad x \in \mathbb{Z}^3.
\label{eq:Hinf}
\end{equation}
For each integer $L \ge 1$, define the centered nested cube
\begin{equation}
\Lambda_L := \big([-\lfloor (L-1)/2\rfloor,\, \lfloor L/2\rfloor] \cap \mathbb{Z}\big)^3 \subset \mathbb{Z}^3,
\label{eq:cubes}
\end{equation}
of volume $N_L := |\Lambda_L| = L^3$, so $0 \in \Lambda_L \subset \Lambda_{L+1}$. Identifying $\Lambda_L$ with the discrete torus $\mathbb{T}_L^3 = (\mathbb{Z}/L\mathbb{Z})^3$ via $x \mapsto x \bmod L\mathbb{Z}^3$, we couple the periodic finite-volume Hamiltonians across all sizes $L \ge 1$ on the \emph{same} disorder field by
\begin{equation}
H_L := H_{0,L} + \lambda \operatorname{diag}(V|_{\Lambda_L}) \quad \text{on } \ell^2(\Lambda_L),
\label{eq:HL}
\end{equation}
where $H_{0,L}$ is the periodic nearest-neighbor negative hopping on $\mathbb{T}_L^3$. Writing $E_1(H_L) \le \cdots \le E_{N_L}(H_L)$ for the eigenvalues of $H_L$ and $\rho_\lambda$ for the density of states of $H_\lambda$, the deterministically unfolded eigenvalue point process at a fixed energy $E$ is
\begin{equation}
\begin{gathered}
\xi_L := \sum_{j=1}^{N_L} \delta_{X_j^{(L)}},\\
X_j^{(L)} := N_L \rho_\lambda(E)\big(E_j(H_L) - E\big).
\end{gathered}
\label{eq:xiL}
\end{equation}

Fixed-energy GOE statistics for the three-dimensional box law were obtained by Goel~\cite{GoelLevels,GoelWaves} on the larger window $I_3 = -6 + (e_2/2, e_2)$ (including gap statistics and a joint limit with the environment), and in a vanishing-disorder regime for general finite-moment potentials by Yang and Yin~\cite{YYfinite}. The periodic-cube ensemble comparison used here was summarized in Ref.~\cite{WenOverview} (v2.0.0) and written out in full in the supplementary note~\cite{WenLevelNote} (v3.7.0, Zenodo 25865918), which we include here as the Supplement (retaining its Secs.~I--V, Appendices~A--D, external estimates guide, and bibliography).

Our focus is \emph{single-sample cross-scale statistics} and their coupling to the \emph{local spectral weight}. Section~\ref{sec:transfer} proves an unconditional cross-scale transfer theorem on $\mathbb{Z}^d$ from torus translation invariance and the Galicza--Pete $L^2$ projection bound~\cite[Theorem~1.1]{GP20}. Section~\ref{sec:single-goe} applies it to lift the Supplement's fixed-energy GOE limit to almost-sure logarithmic and lacunary scale averages at every $E \in J$ (including all polynomial local counts), contrasting with fixed-box energy averaging in the localized phase~\cite[Theorem~0.1]{Klopp11}. Section~\ref{sec:local} introduces the center-site smoothed spectral weight at height $h_L = L^{-a}$ ($0 < a < 1$), proves an unconditional exponential boundary error to the infinite-volume resolvent, combines it with Ref.~\cite[Eqs.~(Pt1), (Pt9)]{Wen37} (the v3.7.0 main text of Zenodo 25865918) to derive the random local-unfolding dilation $Q_0(E)/(\pi\rho_\lambda(E))$ and Einstein calibration $\sigma(E) = \rho_\lambda(E)D(E)$, and proves joint convergence with shrinking-filter wavepackets. Section~\ref{sec:supplement} summarizes the physical steps of the Supplement and compares with the literature. Figure~\ref{fig:sampling} illustrates the nested sampling geometry and local-weight dilation, while Table~\ref{tab:scope} specifies which conclusions are unconditional and which rely on~\cite{OAI26} or~\cite{YY26}.

\begin{figure*}[t]
\centering\includegraphics[width=\textwidth]{Sampling.pdf}
\caption{\label{fig:sampling}Single-sample multi-scale sampling and local-weight dilation (schematic, non-numerical). (a)~One disorder field $V$ on $\mathbb{Z}^3$ restricted to centered nested periodic cubes $\Lambda_{L_1} \subset \Lambda_{L_2} \subset \Lambda_{L_3}$, probing microscopic windows $O(N_L^{-1})$ at a single fixed energy $E \in J$ across sizes $L$ (weighted by $1/L$ or lacunary equal weights). Around site $0$, the resolvent smoothing height $h_L = L^{-a}$ ($0 < a < 1$) keeps the Combes--Thomas decay length $O(L^a)$ strictly inside $\Lambda_L$. (b)~The same dimensionless eigenvalue pattern under deterministic DOS unfolding $X_j^{(L)} = N_L\rho_\lambda(E)(E_j(H_L)-E)$ calibrated by $\rho_\lambda(E) = \sigma(E)/D(E)$ (unit intensity, top) versus local-weight unfolding $\widetilde{X}_j^{(L)} = \alpha_L X_j^{(L)}$ (bottom), illustrated for a sample with $\alpha = Q_0(E)/(\pi\rho_\lambda(E)) > 1$: coordinates stretch by $\alpha$, lowering the sample intensity to $1/\alpha = \pi\rho_\lambda(E)/Q_0(E)$.}
\end{figure*}

\begin{table*}[t]
\caption{\label{tab:scope}Scope and external-input dependence of the main results at fixed sufficiently small $\lambda > 0$ and deterministic $E \in J$.}
\small\setlength{\tabcolsep}{3pt}\begin{tabular}{p{.22\textwidth}p{.33\textwidth}p{.17\textwidth}p{.22\textwidth}}
\toprule
Result & Mathematical content & Mode & External inputs \\
\midrule
Lemma~\ref{lem:GP}, Theorem~\ref{thm:transfer} & Cross-scale transfer, $O((L/M)^{d/2})$ covariance, stable \& scale-averaged limits & $L^2$, weak in prob., a.s.\ weak & None (unconditional; uses~\cite[Thm.~1.1]{GP20}) \\
Proposition~\ref{prop:local-weight} & Exponential boundary error; $Q_{0,L}(E) \to Q_0(E) > 0$; $Q_0(E)$ atomless & Deterministic bound; a.s.\ \& $L^1$ & Boundary bound unconditional; limit uses~\cite{OAI26} via~\cite{Wen37} \\
Theorem~\ref{thm:single-goe} & Single-sample $\widehat{\Pi}_X, \widehat{\Pi}_K^{\mathrm{lac}} \Rightarrow \mathcal{L}(\mathrm{Sine}_1)$; polynomial local counts & a.s.\ (all $X$ or $K$), fixed $E \in J$ & \cite{OAI26,YY26} via Supplement (factorial bound unconditional) \\
Theorem~\ref{thm:local-unfolding} & Local-weight unfolding $\widetilde{\xi}_L = D_{\alpha_L}\xi_L$; dilation $\alpha = Q_0/(\pi\rho_\lambda)$, intensity $\alpha^{-1}$ & Weak in law \& a.s.\ cross-scale & \cite{OAI26,YY26} via Supplement; \cite{OAI26} via~\cite{Wen37} \\
Proposition~\ref{prop:exact-readout} & Exact local reading and $o(N_L)$ off-origin sites & Weak in probability & Same as Theorem~\ref{thm:local-unfolding} \\
Theorem~\ref{thm:joint-pt9} & Joint limit of $(\xi_L, Q_{0,L}, W_L^{(1)},\dots,W_L^{(r)})$ with $\mathrm{Sine}_1 \perp\!\!\!\perp Q_0(E)$ & Joint in law, $T_L\delta_L\to\infty$ & \cite{OAI26,YY26} via Supplement; \cite{OAI26} via~\cite{Wen37} \\
\bottomrule
\end{tabular}
\end{table*}

\section{Unconditional Cross-Scale Transfer Theorem}\label{sec:transfer}

Throughout this section let $d \ge 1$ be arbitrary and let $V = (V_x)_{x \in \mathbb{Z}^d}$ be i.i.d.\ random variables taking values in any measurable space $(\mathcal{X}, \mathcal{A})$, with $\mathcal{F}_S = \sigma(V_x : x \in S)$ and $\mathcal{F}_{\mathbb{Z}^d} = \sigma(V)$. For each integer $L \ge 1$, set $\Lambda_L := ([-\lfloor(L-1)/2\rfloor, \lfloor L/2\rfloor] \cap \mathbb{Z})^d$, $N_L := L^d$, and identify $\Lambda_L$ with the torus $\mathbb{T}_L^d = (\mathbb{Z}/L\mathbb{Z})^d$. Denote torus shifts by $(\tau_a v)_x := v_{x+a}$ ($a \in \mathbb{T}_L^d$). An $\mathcal{F}_{\Lambda_L}$-measurable functional $F = f(V|_{\Lambda_L})$ is \emph{$\mathbb{T}_L^d$-translation-invariant} if $f(\tau_a V|_{\Lambda_L}) = f(V|_{\Lambda_L})$ almost surely for all $a \in \mathbb{T}_L^d$.

\subsection{Galicza--Pete projection bound}

The quantitative decorrelation across nested cubes follows from the $L^2$ conditional-variance bound of Galicza and Pete~\cite[Theorem~1.1]{GP20}, proved there to rule out sparse reconstruction of translation-invariant spin observables. We include the short ANOVA proof so that all constants and hypotheses are explicit.

\begin{lemma}[Galicza--Pete~\cite{GP20}, Theorem~1.1]\label{lem:GP}
If $F \in L^2(\Omega, \mathcal{F}_{\Lambda_L}, \mathbb{P})$ is $\mathbb{T}_L^d$-translation-invariant and $S \subseteq \Lambda_L$ is deterministic, then
\begin{equation}
\Var\!\big(\mathbb{E}[F \mid V_S]\big) \le \frac{|S|}{N_L}\,\Var(F).
\label{eq:GP}
\end{equation}
Consequently, for any $G \in L^2(\Omega, \mathcal{F}_S, \mathbb{P})$ and any $\mathbb{T}_M^d$-translation-invariant $F_M \in L^2(\Omega, \mathcal{F}_{\Lambda_M}, \mathbb{P})$ with $S \subseteq \Lambda_M$,
\begin{equation}
|\Cov(G, F_M)| \le \sqrt{\frac{|S|}{N_M}}\,\sqrt{\Var(G)\,\Var(F_M)}.
\label{eq:cov-general}
\end{equation}
In particular, for $S = \Lambda_L \subseteq \Lambda_M$ ($1 \le L \le M$),
\begin{equation}
|\Cov(F_L, F_M)| \le \left(\frac{L}{M}\right)^{d/2}\sqrt{\Var(F_L)\,\Var(F_M)}.
\label{eq:cov-scale}
\end{equation}
\end{lemma}

\begin{proof}
Center $F$. Let $P_x$ average out the coordinate at $x$. The commuting orthogonal projections $P_x$ give the ANOVA expansion $F=\sum_{A\ne\varnothing} F_A$ by expanding $\prod_x(P_x+(1-P_x))F$, choosing $1-P_x$ precisely on $A$. Conditioning on $V_U$ keeps exactly $A\subseteq U$. Since $F$ is invariant, averaging over translates of $S$ gives
\[
\Var(\mathbb E[F\mid V_S])=\sum_{A\ne\varnothing}\|F_A\|_2^2
\frac{\#\{a:A\subseteq S+a\}}{N_L}.
\]
For every nonempty $A$, picking any $x_0 \in A$ shows $A \subseteq S + a \Rightarrow a \in x_0 - S$, so the count is at most $|S|$. This yields~\eqref{eq:GP}. For~\eqref{eq:cov-general}, condition on $V_S$ and apply Cauchy--Schwarz with~\eqref{eq:GP} on $\Lambda_M$; setting $S = \Lambda_L$ gives~\eqref{eq:cov-scale}.
\end{proof}

\subsection{Abstract transfer theorem}

Put $H_X := \sum_{L=1}^X L^{-1}$. For real random variables $(F_L)_{L\ge 1}$ and a strictly increasing integer sequence $(L_k)_{k\ge 1}$, define
\begin{equation}
\mathcal{A}_X(F) := \frac{1}{H_X}\sum_{L=1}^X \frac{F_L}{L}, \quad \mathcal{B}_K(F) := \frac{1}{K}\sum_{k=1}^K F_{L_k}.
\label{eq:scale-avgs}
\end{equation}
For random elements $(\xi_L)_{L\ge 1}$ in a Polish space $\mathcal{S}$, define the random empirical laws in $\mathcal{P}(\mathcal{S})$ (with the weak topology):
\begin{equation}
\begin{gathered}
\widehat{\Pi}_X := \frac{1}{H_X}\sum_{L=1}^X \frac{1}{L}\,\delta_{\xi_L},\\
\widehat{\Pi}_K^{\mathrm{lac}} := \frac{1}{K}\sum_{k=1}^K \delta_{\xi_{L_k}}.
\end{gathered}
\label{eq:emp-laws}
\end{equation}

\begin{theorem}[Unconditional cross-scale transfer]\label{thm:transfer}
Let $d \ge 1$ and let $(\xi_L)_{L \ge 1}$ be $\mathcal{F}_{\Lambda_L}$-measurable, $\mathbb{T}_L^d$-translation-invariant random elements in a Polish space $\mathcal{S}$ with $\xi_L \Rightarrow \xi_\infty$ in distribution as $L \to \infty$ (all integers $L$), where $\mu_\infty := \mathcal{L}(\xi_\infty) \in \mathcal{P}(\mathcal{S})$. Then:
\begin{enumerate}
\item[(i)] \emph{$o(N_L)$ reveal invariance.} For any deterministic $S_L \subseteq \Lambda_L$ with $|S_L|/N_L \to 0$ and any $\Phi \in C_b(\mathcal{S})$,
\begin{equation}
\mathbb{E}[\Phi(\xi_L) \mid V_{S_L}] \longrightarrow \mathbb{E}[\Phi(\xi_\infty)] \quad \text{in } L^2(\mathbb{P}),
\label{eq:reveal}
\end{equation}
so the regular conditional law $\mathcal{L}(\xi_L \mid V_{S_L})$ converges weakly to $\mu_\infty$ in probability (with no conditioning on specially chosen rare realizations of $V_{S_L}$).
\item[(ii)] \emph{Stable convergence and joint Slutsky limit.} For every bounded $\mathcal{F}_{\mathbb{Z}^d}$-measurable $Z$ and $\Phi \in C_b(\mathcal{S})$,
\begin{equation}
\lim_{L\to\infty}\mathbb{E}[\Phi(\xi_L)\,Z] = \mathbb{E}[\Phi(\xi_\infty)]\,\mathbb{E}[Z].
\label{eq:stable}
\end{equation}
Hence, if $(W_L)_{L\ge 1}$ in a Polish space $\mathcal{Y}$ converges in probability to an $\mathcal{F}_{\mathbb{Z}^d}$-measurable limit $W$, then
\begin{equation}
(\xi_L, W_L) \Longrightarrow (\xi_\infty, W) \quad \text{with } \xi_\infty \perp\!\!\!\perp W.
\label{eq:joint-slutsky}
\end{equation}
\item[(iii)] \emph{Almost-sure cross-scale weak convergence.} Almost surely, $\widehat{\Pi}_X \Rightarrow \mu_\infty$ weakly in $\mathcal{P}(\mathcal{S})$ along all integers $X \to \infty$; the same holds for $\widehat{\Pi}_K^{\mathrm{lac}}$ along all $K \to \infty$ for each predetermined lacunary sequence satisfying $\inf_{k \ge 1} L_{k+1}/L_k \ge q > 1$.
\item[(iv)] \emph{Unbounded nonnegative $L^2$-bounded observables.} Let $(F_L)_{L\ge 1}$ be real, $\mathcal{F}_{\Lambda_L}$-measurable, $\mathbb{T}_L^d$-invariant with $\sup_L \Var(F_L) \le V_0 < \infty$ and $\mathbb{E}[F_L] \to \theta$. If either $\sup_L \|F_L\|_\infty < \infty$ or $F_L \ge 0$ a.s.\ for all $L$, then $\mathcal{A}_X(F) \to \theta$ and $\mathcal{B}_K(F) \to \theta$ almost surely.
\end{enumerate}
\end{theorem}

\begin{proof}
Embed $\mathcal{S}$ as a $G_\delta$ (hence Borel) subset of the Hilbert cube $[0,1]^{\mathbb{N}}$ with closure $\overline{\mathcal{S}}$, take a countable uniform-norm dense subset $\mathcal{C}_0$ of the unit ball of $C(\overline{\mathcal{S}})$, and let $\mathcal{C} = \{\Phi_m : m \ge 1\} \subset C_b(\mathcal{S})$ be its restriction to $\mathcal{S}$. Extending measures in $\mathcal{P}(\mathcal{S})$ by zero on $\overline{\mathcal{S}}\setminus\mathcal{S}$, convergence $\int \Phi_m\,d\nu_n \to \int \Phi_m\,d\nu$ for all $m$ implies $\nu_n \Rightarrow \nu$ on $\overline{\mathcal{S}}$; for any closed $F \subseteq \mathcal{S}$ with closure $\bar F$ in $\overline{\mathcal{S}}$, $\bar F \cap \mathcal{S} = F$ gives $\limsup_n \nu_n(F) = \limsup_n \nu_n(\bar F) \le \nu(\bar F) = \nu(F)$, so $\nu_n \Rightarrow \nu$ on $\mathcal{S}$ by Portmanteau. Thus $d_0(\mu,\nu) := \sum_{m=1}^\infty 2^{-m}|\int \Phi_m\,d\mu - \int \Phi_m\,d\nu|$ metrizes weak convergence on $\mathcal{P}(\mathcal{S})$.

\emph{(i)} Lemma~\ref{lem:GP} gives $\Var(\mathbb{E}[\Phi(\xi_L)\mid V_{S_L}]) \le (|S_L|/N_L)\|\Phi\|_\infty^2 \to 0$, which with $\mathbb{E}[\Phi(\xi_L)] \to \mathbb{E}[\Phi(\xi_\infty)]$ proves~\eqref{eq:reveal}. Applying~\eqref{eq:reveal} to each $\Phi_m \in \mathcal{C}$ and dominated convergence in $d_0$ gives $\mathbb{E}[d_0(\mathcal{L}(\xi_L\mid V_{S_L}), \mu_\infty)] \to 0$.

\emph{(ii)} For bounded $\mathcal{F}_{\mathbb{Z}^d}$-measurable $Z$, put $Z_R := \mathbb{E}[Z \mid \mathcal{F}_{\Lambda_R}]$; L\'evy's upward martingale theorem yields $\|Z - Z_R\|_2 \to 0$. For $L \ge R$, Lemma~\ref{lem:GP} and Cauchy--Schwarz give
\[
|\Cov(\Phi(\xi_L), Z)| \le \|\Phi\|_\infty\big[(R/L)^{d/2}\|Z\|_2+\|Z-Z_R\|_2\big].
\]
Sending $L \to \infty$ then $R \to \infty$ proves~\eqref{eq:stable}. Taking $Z = \Psi(W)$ ($\Psi \in C_b(\mathcal{Y})$), tightness of the marginals gives tightness of $(\xi_L, W)$ and product tests identify the limit $(\xi_\infty, W)$ with $\xi_\infty \perp\!\!\!\perp W$. Since $d_{\mathcal{Y}}(W_L, W) \to 0$ in probability, Slutsky's theorem yields~\eqref{eq:joint-slutsky}.

\emph{(iv)} Since $H_X \to \infty$, $\mathbb{E}[\mathcal{A}_X(F)] \to \theta$ and $\mathbb{E}[\mathcal{B}_K(F)] \to \theta$. By~\eqref{eq:cov-scale},
\[
\Var(\mathcal{A}_X(F)) \le \frac{2V_0}{H_X^2}\sum_{M=1}^X \frac{1}{M^{1+d/2}}\sum_{L=1}^M L^{d/2-1}.
\]
The inner sum is at most $M^{d/2}$ for $d \ge 2$ (as $L^{d/2-1} \le M^{d/2-1}$) and at most $\int_0^M x^{-1/2}\,dx = 2M^{1/2}$ for $d = 1$. Setting $C_d := 2$ ($d \ge 2$) and $C_1 := 4$ yields
\begin{equation}
\Var(\mathcal{A}_X(F)) \le \frac{C_d V_0}{H_X} \le \frac{C_d V_0}{\log(X+1)}.
\label{eq:var-log}
\end{equation}
Along $X_n := \lfloor e^{n^2} \rfloor$, $H_{X_n} > n^2$, so Chebyshev's inequality gives $\mathbb{P}(|\mathcal{A}_{X_n}(F) - \mathbb{E}\mathcal{A}_{X_n}(F)| > \varepsilon) \le C_d V_0/(\varepsilon^2 n^2)$, summable in $n$. Borel--Cantelli yields $\mathcal{A}_{X_n}(F) \to \theta$ a.s. For $X \in [X_n, X_{n+1}]$, write $S_X := \sum_{L=1}^X F_L/L$ and note $(H_{X_{n+1}} - H_{X_n})/H_{X_n} = O(1/n) \to 0$ and $H_{X_{n+1}}/H_{X_n} \to 1$. If $|F_L| \le B$, then $|\mathcal{A}_X(F) - \mathcal{A}_{X_n}(F)| \le 2B(H_{X_{n+1}} - H_{X_n})/H_{X_n} \to 0$. If $F_L \ge 0$ a.s., monotonicity of $S_X$ gives
\begin{equation}
\frac{H_{X_n}}{H_{X_{n+1}}}\mathcal{A}_{X_n}(F) \le \mathcal{A}_X(F) \le \frac{H_{X_{n+1}}}{H_{X_n}}\mathcal{A}_{X_{n+1}}(F),
\label{eq:monotone-interp}
\end{equation}
forcing $\mathcal{A}_X(F) \to \theta$ a.s.\ along all $X$. For lacunary $(L_k)$ with $L_{k+1}/L_k \ge q > 1$,~\eqref{eq:cov-scale} gives
\begin{equation}
\begin{aligned}
\Var(\mathcal{B}_K(F)) &\le \frac{2V_0}{K^2}\sum_{k=1}^K \sum_{j=1}^k q^{-\frac{d}{2}(k-j)}\\
&\le \frac{2V_0}{(1 - q^{-d/2})K}.
\end{aligned}
\label{eq:var-lac}
\end{equation}
Chebyshev and Borel--Cantelli along $K_n = n^2$ plus identical bounded or monotone interpolation across $[n^2, (n+1)^2]$ yield $\mathcal{B}_K(F) \to \theta$ a.s.

\emph{(iii)} Apply the bounded case of~(iv) to $F_L = \Phi_m(\xi_L)$ for each $\Phi_m \in \mathcal{C}$ and intersect the countably many full-measure events; since $\mathcal{C}$ is convergence-determining, $\widehat{\Pi}_X \Rightarrow \mu_\infty$ and $\widehat{\Pi}_K^{\mathrm{lac}} \Rightarrow \mu_\infty$ a.s.
\end{proof}

\section{Single-Sample GOE Statistics Across Scales}\label{sec:single-goe}

Specialize now to $d = 3$ and the uniform Anderson model~\eqref{eq:Hinf}--\eqref{eq:HL}. Let $\mathcal{M}_p(\mathbb{R})$ be the Polish space of locally finite counting measures on $\mathbb{R}$ with the vague topology, and let $\mathrm{Sine}_1$ denote the unit-intensity GOE bulk process ($\mathbb{E}[\mathrm{Sine}_1(I)] = |I|$). Set $J := -6 + (5e_2/8, 7e_2/8) \Subset I_3 := -6 + (e_2/2, e_2)$ with $e_2>0$ from~\cite[Theorem~1.1, (2)]{OAI26}, and write $\nu_\lambda(B) = \mathbb{E}\langle \delta_0, 1_B(H_\lambda)\delta_0\rangle$ for the expected local spectral measure at the origin.

\begin{remark}[External inputs and conditionality]\label{rem:inputs}
The ensemble GOE limit~\eqref{eq:marginal-goe} below is taken from the Supplement~\cite{WenLevelNote} and uses two external manuscripts as hypotheses: the finite-matrix exploration estimates of the September~23, 2026 preprint~\cite{OAI26} and the intermediate continuation, tensor-transport, and comparison estimates of the December~16, 2026 Gaussian Anderson draft of Yang and Yin~\cite{YY26} (marked proposed, with verification in progress), itemized in the Supplement's External estimates guide. No universality theorem of~\cite{YY26} is invoked for uniform disorder. By contrast, Theorem~\ref{thm:transfer}, the boundary bound in Proposition~\ref{prop:local-weight}(i), and the factorial bound~\eqref{eq:factorial-bound} are unconditional, while the pointwise local resolvent and transport results imported from Ref.~\cite{Wen37} in Sec.~\ref{sec:local} rely only on~\cite{OAI26}, not on~\cite{YY26}.
\end{remark}

Under the inputs of Remark~\ref{rem:inputs}, for sufficiently small fixed $\lambda > 0$, Supplement Sec.~I and App.~A.1 construct a strictly positive continuous representative $\rho_\lambda : J \to (0,\infty)$ of the density of states ($\nu_\lambda(dE) = \rho_\lambda(E)\,dE$ on $J$), and prove that at \emph{every} fixed $E \in J$ with this continuous representative (hence at Lebesgue-almost every fixed $E \in J$ for any measurable version), the unfolded process~\eqref{eq:xiL} satisfies
\begin{equation}
\xi_L \Longrightarrow \mathrm{Sine}_1 \quad \text{in law in } \mathcal{M}_p(\mathbb{R}) \text{ as } L \to \infty,
\label{eq:marginal-goe}
\end{equation}
along all integer $L$, without energy averaging (Supplement, Sec.~I and App.~D). Writing $(x)_m := x(x-1)\cdots(x-m+1)$, the uniform site density further gives the unconditional all-order factorial moment bound (Supplement, App.~D)
\begin{equation}
\mathbb{E}\big[(\xi_L(I))_m\big] \le \left(\frac{C_\lambda |I|}{\rho_\lambda(E)}\right)^m
\label{eq:factorial-bound}
\end{equation}
with $C_\lambda=1/(2\lambda)$, for every bounded interval $I \subset \mathbb{R}$, integer $m \ge 1$, and $L \ge 1$, via iterated site averaging and principal-minor interlacing; see also Ref.~\cite[Lemma~6.1]{GoelLevels}.

\begin{theorem}[Single-sample GOE level statistics]\label{thm:single-goe}
Assume the external inputs of Remark~\ref{rem:inputs}, fix $\lambda > 0$ sufficiently small, and let $\rho_\lambda$ be the continuous density-of-states representative on $J$ from Supplement Sec.~I and App.~A.1. The probability-one event below can depend on the energy and the chosen lacunary sequence. Then for \emph{every} fixed $E \in J$ (and thus for Lebesgue-almost every fixed $E \in J$ under any measurable version of the density of states), the coupled processes $(\xi_L)_{L \ge 1}$ in~\eqref{eq:xiL} satisfy:
\begin{enumerate}
\item[(i)] \emph{Almost-sure cross-scale weak convergence.} Almost surely, $\widehat{\Pi}_X \Rightarrow \mathcal{L}(\mathrm{Sine}_1)$ weakly in $\mathcal{P}(\mathcal{M}_p(\mathbb{R}))$ as $X \to \infty$, and $\widehat{\Pi}_K^{\mathrm{lac}} \Rightarrow \mathcal{L}(\mathrm{Sine}_1)$ as $K \to \infty$ for each predetermined lacunary sequence $(L_k)$ with $\inf_k L_{k+1}/L_k > 1$.
\item[(ii)] \emph{$o(N_L)$ reveal invariance and stable convergence.} For deterministic $S_L \subseteq \Lambda_L$ with $|S_L|/L^3 \to 0$, $\mathcal{L}(\xi_L \mid V_{S_L}) \Rightarrow \mathcal{L}(\mathrm{Sine}_1)$ weakly in probability; moreover $\xi_L$ converges stably to $\mathrm{Sine}_1$ independently of $\mathcal{F}_{\mathbb{Z}^3}$.
\item[(iii)] \emph{Polynomial local counting observables.} For any bounded intervals $I_1,\dots,I_p \subset \mathbb{R}$ and any real polynomial $P$, almost surely
\begin{equation}
\begin{gathered}
\mathcal{A}_X\big(P(\xi_\cdot(I_1),\dots,\xi_\cdot(I_p))\big)\\
\longrightarrow \mathbb{E}\big[P(\mathrm{Sine}_1(I_1),\dots,\mathrm{Sine}_1(I_p))\big],
\end{gathered}
\label{eq:poly-counts}
\end{equation}
and likewise for $\mathcal{B}_K$. In particular, on a single full-measure event $\Omega_E$ (depending on $E$), simultaneously for every bounded interval $I \subset \mathbb{R}$ of length $s > 0$ and every $m \ge 1$,
\begin{equation}
\frac{1}{H_X}\sum_{L=1}^X \frac{1}{L}\,(\xi_L(I))_m \longrightarrow \mathbb{E}\big[(\mathrm{Sine}_1(I))_m\big];
\label{eq:fact-as}
\end{equation}
for $m = 2$, the limit is $2\int_0^s (s-u)\rho_2(u)\,du = \pi^2 s^3/18 + O(s^4)$ as $s \downarrow 0$.
\end{enumerate}
\end{theorem}

\begin{proof}
For every $a \in \mathbb{T}_L^3$, unitary torus translation conjugates $H_L(V|_{\Lambda_L})$ to $H_L(\tau_a V|_{\Lambda_L})$, preserving all eigenvalues. Since $E$ and $\rho_\lambda(E)$ are deterministic, $\xi_L$ is $\mathcal{F}_{\Lambda_L}$-measurable and $\mathbb{T}_L^3$-invariant in $\mathcal{M}_p(\mathbb{R})$, so Theorem~\ref{thm:transfer}(i)--(iii) with $d=3$ and~\eqref{eq:marginal-goe} yields~(i) and~(ii).

For~(iii), split $P = P_+ - P_-$ into polynomials with nonnegative coefficients and put $F_L^\pm := P_\pm(\xi_L(I_1),\dots,\xi_L(I_p)) \ge 0$. Because $x^r$ is a linear combination of $(x)_1,\dots,(x)_r$,~\eqref{eq:factorial-bound} and H\"older's inequality yield $\sup_L \mathbb{E}[(F_L^\pm)^2] < \infty$. Since $\mathrm{Sine}_1$ has no fixed atoms,~\eqref{eq:marginal-goe} implies $(\xi_L(I_1),\dots,\xi_L(I_p)) \Rightarrow (\mathrm{Sine}_1(I_1),\dots,\mathrm{Sine}_1(I_p))$; uniform integrability then gives $\mathbb{E}[F_L^\pm] \to \mathbb{E}[P_\pm(\mathrm{Sine}_1(I_1),\dots,\mathrm{Sine}_1(I_p))]$, and Theorem~\ref{thm:transfer}(iv) proves~\eqref{eq:poly-counts}. Intersecting the countably many full-measure events for~\eqref{eq:fact-as} over rational-endpoint intervals $J'$ and $m \ge 1$ gives $\Omega_E$; for any bounded interval $I$, sandwiching $J_- \subset I \subset J_+$ with monotonicity of $(\cdot)_m$ and letting $J_- \uparrow I^\circ$, $J_+ \downarrow \overline{I}$ extends~\eqref{eq:fact-as} to all $I$ simultaneously on $\Omega_E$. Here $\rho_2$ denotes the two-point correlation density of $\mathrm{Sine}_1$ at separation $u$~\cite{DG05}. The small-$s$ expansion for $m=2$ is proved in Supplement App.~D.
\end{proof}

\begin{remark}[Fixed energy vs.\ single-box energy averaging]\label{rem:klopp}
Theorem~\ref{thm:single-goe} is a \emph{fixed-energy, scale-averaged} theorem: $E \in J$ is fixed while $L$ varies on one disorder field (with $\Omega_E$ allowed to depend on $E$ and the chosen sequence). By contrast, Klopp~\cite[Theorem~0.1]{Klopp11} proves almost-sure Poisson ergodicity in the localized (large-disorder) regime by \emph{averaging over energy} inside a single large box. In the delocalized bulk, eigenvalues are sampled at a fixed energy, and the covariance bound uses the square root $(L/M)^{3/2}$ of the volume ratio across nested tori via Lemma~\ref{lem:GP}.
\end{remark}

\section{Local Spectral Weight, Random Unfolding, and Joint Wavepacket Law}\label{sec:local}

On the same sample $V$, probe the center site $0 \in \Lambda_L$ at smoothing height $h_L := L^{-a}$ with fixed $a \in (0,1)$, so
\begin{equation}
N_L^{-1} = L^{-3} \ll L^{-2} \ll L^{-1} \ll h_L = L^{-a} \ll 1.
\label{eq:scale-hier}
\end{equation}
Write $R_L(x,y; z) := \langle \delta_x, (H_L - z)^{-1}\delta_y\rangle$ and $R_\infty(x,y; z) := \langle \delta_x, (H_\lambda - z)^{-1}\delta_y\rangle$ ($\Im z > 0$), and define the center-site smoothed spectral weight
\begin{equation}
\rho_{0,L}(E) := Q_{0,L}(E)/\pi,\quad Q_{0,L}(E) := \Im R_L(0,0; E + i h_L).
\label{eq:Q0L}
\end{equation}

\subsection{Boundary error, sample limit, and nondegeneracy}

In Ref.~\cite[Sec.~III, Pt1 and Pt3--Pt4]{Wen37} (v3.7.0 of Zenodo 25865918, using only~\cite{OAI26}), for sufficiently small fixed $\lambda > 0$ and every deterministic $E \in I_\lambda = (-r_-, r_-)$ (Ref.~\cite[Eq.~(O1)]{Wen37}, with $r_- > 6$, hence $\overline{J} \subset I_\lambda$): (a)~$R_\infty(0,0; E+ih) \to Z_0(E)$ a.s.\ as $h \downarrow 0$ with $Q_0(E) := \Im Z_0(E) > 0$ a.s.\ and $\Im R_\infty(0,0; E+ih) \to Q_0(E)$ in $L^1(\mathbb{P})$; (b)~$n(E) := \mathbb{E}[Q_0(E)]/\pi$ is positive and continuous; and (c)~the dc conductivity $\sigma(E)$ and diffusivity $D(E)$ are positive, finite, and continuous, satisfying the Einstein relation (Ref.~\cite[Eq.~(Pt1)]{Wen37})
\begin{equation}
\sigma(E) = n(E)\,D(E).
\label{eq:einstein}
\end{equation}
Since $\rho_\lambda$ (Supplement, App.~A.1) and $n$ are both continuous densities of $\nu_\lambda$ on $J$, they agree identically:
\begin{equation}
\rho_\lambda(E) = n(E) = \frac{\mathbb{E}[Q_0(E)]}{\pi} = \frac{\sigma(E)}{D(E)} \qquad \forall\, E \in J.
\label{eq:dos-match}
\end{equation}

We use the exponential conjugation of Combes and Thomas~\cite{CT73}; compare the local-profile estimates in Proposition~3.1 of Refs.~\cite{GoelLevels,GoelWaves}.

\begin{proposition}[Center-site spectral weight]\label{prop:local-weight}
Let $L \ge 3$, $E \in \mathbb{R}$, $h > 0$, and $r_L := \lfloor (L-1)/2 \rfloor$.
\begin{enumerate}
\item[(i)] \emph{Deterministic exponential boundary error (unconditional).} For every real potential $V : \mathbb{Z}^3 \to \mathbb{R}$, with $\mu := \log(1 + h/12)$,
\begin{equation}
\big|R_L(0,0; E + ih) - R_\infty(0,0; E + ih)\big| \le \frac{12}{h^2}\exp(-\mu r_L).
\label{eq:boundary-err}
\end{equation}
For $h = L^{-a}$ ($0 < a < 1$) and $L \ge 6$, this error is at most $12 L^{2a}\exp(-L^{1-a}/39) \to 0$.
\item[(ii)] \emph{Sample limit (using~\cite{OAI26} via Ref.~\cite{Wen37}).} For sufficiently small fixed $\lambda > 0$ and every deterministic $E \in I_\lambda$ (in particular $E \in J$), there is a full-measure event (independent of $a$) on which, simultaneously for all $a \in (0,1)$, $R_L(0,0; E + i L^{-a}) \to Z_0(E)$ and
\begin{equation}
Q_{0,L}(E) \longrightarrow Q_0(E) > 0 \quad \text{a.s.\ and in } L^1(\mathbb{P}).
\label{eq:Q0L-limit}
\end{equation}
\item[(iii)] \emph{Strict nondegeneracy.} Under~(ii), the law of $Q_0(E)$ is atomless: $\mathbb{P}(Q_0(E) = c) = 0$ for all $c \in \mathbb{R}$, so $\mathbb{P}(Q_0(E) = \pi\rho_\lambda(E)) = 0$ and $\Var(Q_0(E)) \in (0,\infty]$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{(i)} On $\ell^2(\mathbb{Z}^3) = \ell^2(\Lambda_L) \oplus \ell^2(\mathbb{Z}^3\setminus\Lambda_L)$, set $\widetilde{H}_L := H_L \oplus H_{\Lambda_L^c}$, where $H_{\Lambda_L^c}$ is the Dirichlet restriction of $H_\lambda$ outside $\Lambda_L$. Then $\langle \delta_0, (\widetilde{H}_L - z)^{-1}\delta_0\rangle = R_L(0,0; z)$ ($z = E + ih$). Because $H_\lambda$ and $\widetilde{H}_L$ share the same potential and interior hopping, $W_L := H_\lambda - \widetilde{H}_L$ is supported on $\partial_L := \partial^{\mathrm{in}}\Lambda_L \cup \partial^{\mathrm{out}}\Lambda_L$ (cut bonds plus periodic wrap-around bonds). For $L \ge 3$, every row sum of $|W_L|$ is $1$ on $\partial^{\mathrm{out}}\Lambda_L$ and at most $6$ on $\partial^{\mathrm{in}}\Lambda_L$, so $\|W_L\| \le 6$ by Schur's test; also $|x|_\infty \ge r_L$ for all $x \in \partial_L$. Letting $P_{\partial}$ project onto $\partial_L$, the resolvent identity and $\|(\widetilde{H}_L - \bar z)^{-1}\| \le h^{-1}$ give
\begin{equation}
|R_L(0,0;z) - R_\infty(0,0;z)| \le \frac{6}{h}\,\|P_{\partial}(H_\lambda - z)^{-1}\delta_0\|_2.
\label{eq:res-id-bd}
\end{equation}
Define the bounded multiplication operator $(M_w f)(x) := w(x)f(x)$ with $w(x) := \exp(\mu\min(|x|_\infty, r_L))$. Since $M_w$ commutes with $\lambda\operatorname{diag}(V)$, $M_w(H_\lambda - z)M_w^{-1} = H_\lambda - z + B_w$, where $(B_w)_{xy} = -(w(x)/w(y) - 1)$ for $|x-y|_1 = 1$ and $0$ otherwise. Along every bond, $|\min(|x|_\infty, r_L) - \min(|y|_\infty, r_L)| \le 1$, so $|w(x)/w(y) - 1| \le e^\mu - 1$. Schur's test gives $\|B_w\| \le 6(e^\mu - 1) = h/2$ for $\mu = \log(1 + h/12)$. With $\|(H_\lambda - z)^{-1}\| \le h^{-1}$, Neumann inversion yields $\|M_w(H_\lambda - z)^{-1}M_w^{-1}\| \le 2/h$. As $w(0) = 1$ and $w = e^{\mu r_L}$ on $\partial_L$,
\[
\begin{aligned}
e^{\mu r_L}\|P_{\partial}(H_\lambda - z)^{-1}\delta_0\|_2
&\le \|M_w(H_\lambda - z)^{-1}M_w^{-1}\delta_0\|_2\\
&\le 2/h.
\end{aligned}
\]
Inserting this into~\eqref{eq:res-id-bd} gives~\eqref{eq:boundary-err}; for $h = L^{-a} \le 1$ and $L \ge 6$, $\mu \ge h/13$ and $r_L \ge L/3$ give $12L^{2a}\exp(-L^{1-a}/39)$.

\emph{(ii)} Combine the uniform bound~\eqref{eq:boundary-err} with the a.s.\ limit along all $h \downarrow 0$ and the $L^1$ limit in Ref.~\cite[Sec.~III, Pt1 and Pt3--Pt4]{Wen37}.

\emph{(iii)} Conditioning on $V_{\neq 0} := (V_x)_{x \neq 0}$, the rank-one Schur identity at site $0$ (Ref.~\cite[Sec.~III, Pt4]{Wen37}) gives $R_\infty(0,0; E+ih) = (\lambda V_0 - p_h)^{-1}$ with $p_h$ measurable in $\mathcal{F}_{\mathbb{Z}^3\setminus\{0\}}$ and $\Im p_h \ge h > 0$. Taking $h \downarrow 0$, $p_h = \lambda V_0 - R_\infty(0,0; E+ih)^{-1} \to p_0 = a_0 + i b_0$ a.s., where $(a_0, b_0)$ is independent of $V_0$. Taking imaginary parts gives
\begin{equation}
Q_0(E) = \frac{b_0}{(\lambda V_0 - a_0)^2 + b_0^2} \quad \text{a.s.},
\label{eq:schur-Q0}
\end{equation}
so $b_0 > 0$ a.s. For any fixed $a_0$, $b_0 > 0$, and $c \in \mathbb{R}$,~\eqref{eq:schur-Q0} equals $c$ for at most two values of $V_0 \in [-1,1]$. Since $V_0 \sim \mathrm{Unif}[-1,1]$ is independent of $(a_0, b_0)$, $\mathbb{P}(Q_0(E) = c \mid a_0, b_0) = 0$ a.s., whence $\mathbb{P}(Q_0(E) = c) = 0$ and $\Var(Q_0(E)) \in (0,\infty]$.
\end{proof}

\subsection{Local-weight unfolding and Einstein calibration}

Unfolding the eigenvalues of $H_L$ instead by the same sample's local weight $\rho_{0,L}(E) = Q_{0,L}(E)/\pi$ defines
\begin{equation}
\begin{gathered}
\widetilde{\xi}_L := \sum_{j=1}^{N_L} \delta_{\widetilde{X}_j^{(L)}},\\
\widetilde{X}_j^{(L)} := N_L \rho_{0,L}(E)\big(E_j(H_L) - E\big) = \alpha_L X_j^{(L)},
\end{gathered}
\label{eq:xi-tilde}
\end{equation}
with dimensionless random multiplier
\begin{equation}
\alpha_L := \frac{Q_{0,L}(E)}{\pi\rho_\lambda(E)} \longrightarrow \alpha := \frac{Q_0(E)}{\pi\rho_\lambda(E)}
\label{eq:alpha}
\end{equation}
a.s.\ and in $L^1(\mathbb{P})$. Define the dilation map $(D_c\mu)(B) := \mu(c^{-1}B)$ on $\mathcal{M}_p(\mathbb{R})$ for $c > 0$, so $\widetilde{\xi}_L = D_{\alpha_L}\xi_L$ and $\mathbb{E}[(D_c\mathrm{Sine}_1)(I)] = c^{-1}|I|$.

\begin{theorem}[Local-weight unfolding]\label{thm:local-unfolding}
Assume the inputs of Remark~\ref{rem:inputs} and fix sufficiently small $\lambda > 0$, $E \in J$, and $a \in (0,1)$. Then $\alpha = Q_0(E)/(\pi\rho_\lambda(E))$ satisfies $\alpha > 0$ a.s., $\mathbb{E}[\alpha] = 1$, $\mathbb{P}(\alpha = 1) = 0$, and $\Var(\alpha) \in (0,\infty]$, and:
\begin{enumerate}
\item[(i)] \emph{Mixture over samples.} As $L \to \infty$,
\begin{equation}
\begin{gathered}
(\xi_L, \alpha_L, \widetilde{\xi}_L) \Longrightarrow (\mathrm{Sine}_1,\, \alpha,\, D_\alpha\mathrm{Sine}_1),\\
\mathrm{Sine}_1 \perp\!\!\!\perp \alpha,
\end{gathered}
\label{eq:local-uncond}
\end{equation}
so $\widetilde{\xi}_L$ converges to a nontrivial scale mixture of $\mathrm{Sine}_1$ with conditional intensity $\alpha^{-1} = \pi\rho_\lambda(E)/Q_0(E)$ and unconditional intensity $\mathbb{E}[\alpha^{-1}] \in (1, \infty]$.
\item[(ii)] \emph{Single-sample cross-scale limit.} Almost surely, the empirical law $\widetilde{\Pi}_X(\omega) := H_X^{-1}\sum_{L=1}^X L^{-1}\delta_{\widetilde{\xi}_L(\omega)}$ obeys
\begin{equation}
\widetilde{\Pi}_X(\omega) \Longrightarrow \mathcal{L}\big(D_{\alpha(\omega)}\mathrm{Sine}_1\big)
\label{eq:local-as}
\end{equation}
weakly in $\mathcal{P}(\mathcal{M}_p(\mathbb{R}))$ as $X \to \infty$ (and likewise for lacunary $\widetilde{\Pi}_K^{\mathrm{lac}}(\omega)$), with dilation $\alpha(\omega) = Q_0(E)(\omega)/(\pi\rho_\lambda(E))$ and intensity $\alpha(\omega)^{-1} \neq 1$ a.s.
\item[(iii)] \emph{Locally unfolded factorial counts.} On a single full-measure event, for every bounded interval $I$ of length $s > 0$ and every $m \ge 1$,
\begin{equation}
\begin{gathered}
\frac{1}{H_X}\sum_{L=1}^X \frac{1}{L}\,(\widetilde{\xi}_L(I))_m\\
\longrightarrow \mathbb{E}_{\mathrm{Sine}_1}\!\big[\big(\mathrm{Sine}_1(\alpha^{-1} I)\big)_m\big];
\end{gathered}
\label{eq:local-fact}
\end{equation}
the empirical count ($m=1$) tends to $\alpha^{-1}s$, and the second factorial moment ($m=2$) behaves as $\frac{\pi^2}{18}\alpha^{-3} s^3 + O_\omega(s^4)$.
\end{enumerate}
The deterministic scale giving unit intensity is $\rho_\lambda(E) = n(E) = \sigma(E)/D(E)$ from the Einstein calibration~\eqref{eq:einstein}--\eqref{eq:dos-match}.
\end{theorem}

\begin{proof}
Dilation is jointly continuous in the vague topology. Indeed, if $\mu_n\to\mu$ vaguely and $c_n\to c>0$, the functions $f(c_n\,\cdot)$ converge uniformly to $f(c\,\cdot)$ for $f\in C_c(\mathbb R)$. Their supports lie in a common compact set on which the masses of $\mu_n$ are uniformly bounded, so the integrals converge.

\emph{(i)} Since $\alpha_L \to \alpha$ in probability and $\alpha$ is $\mathcal{F}_{\mathbb{Z}^3}$-measurable, Theorem~\ref{thm:single-goe}(ii) and continuity of dilation give~\eqref{eq:local-uncond}. Strict Jensen's inequality for $x \mapsto x^{-1}$ yields $\mathbb{E}[\alpha^{-1}] > 1$ in $(1,\infty]$.

\emph{(ii)} On the full-measure event where $\widehat{\Pi}_X(\omega) \Rightarrow \mathcal{L}(\mathrm{Sine}_1)$ and $\alpha_L(\omega) \to \alpha(\omega) \in (0,\infty)$, form the joint empirical measure $\widehat{\Gamma}_X(\omega) := H_X^{-1}\sum_{L=1}^X L^{-1}\delta_{(\xi_L(\omega),\,\alpha_L(\omega))}$ on $\mathcal{M}_p(\mathbb{R}) \times (0,\infty)$. Its marginals converge weakly to $\mathcal{L}(\mathrm{Sine}_1)$ and $\delta_{\alpha(\omega)}$, making $\{\widehat{\Gamma}_X(\omega)\}$ tight; any subsequential limit has second marginal $\delta_{\alpha(\omega)}$ and hence equals $\mathcal{L}(\mathrm{Sine}_1) \otimes \delta_{\alpha(\omega)}$. Pushing forward by the dilation map yields~\eqref{eq:local-as}; the lacunary case is identical.

\emph{(iii)} On the intersection of $\Omega_E$ (Theorem~\ref{thm:single-goe}(iii)) and $\{\alpha_L \to \alpha \in (0,\infty)\}$, for any $I = [u,v]$ and rational intervals $\overline{J_-} \subset (u/\alpha(\omega), v/\alpha(\omega))$ and $[u/\alpha(\omega), v/\alpha(\omega)] \subset J_+^\circ$, we have $J_- \subset \alpha_L(\omega)^{-1}I \subset J_+$ for all $L \ge L_0(\omega)$. Sandwiching $(\xi_L(J_-))_m \le (\widetilde{\xi}_L(I))_m \le (\xi_L(J_+))_m$, averaging with $1/(LH_X)$, and letting $J_\pm$ approach $\alpha(\omega)^{-1}I$ proves~\eqref{eq:local-fact} with no moment hypothesis on $\alpha^{-1}$.
\end{proof}

\subsection{Conditioning on an exact local reading}\label{sec:exact-readout}

The joint weak limit with the environment in Ref.~\cite[Theorem~1.1(ii)]{GoelWaves} tests against fixed functions of the disorder. Can an observer who knows the exact scalar spectral weight at each size still predict the GOE law? The reading can depend on every site, so a sparse-site projection bound alone does not answer this question. Write $\Pi=\mathcal L(\mathrm{Sine}_1)$.

\begin{proposition}[Conditional law given an exact local readout]\label{prop:exact-readout}
Assume the inputs of Remark~\ref{rem:inputs} and fix sufficiently small $\lambda > 0$, $E \in J$, and $a \in (0,1)$. Let $S_L \subseteq \Lambda_L \setminus \{0\}$ be deterministic with $|S_L|/N_L \to 0$ (including $S_L = \emptyset$), and put $\mathcal{G}_L := \mathcal{F}_{S_L}$. Take either the exact finite-volume readout $Y_L := Q_{0,L}(E)$ or the exact infinite-volume readout $Y_L := Q_0(E)$, separately, and set $\mathcal{H}_L := \mathcal{G}_L \vee \sigma(Y_L)$. Writing $(D_\alpha)_\#\Pi$ for the random probability measure $\omega \mapsto \mathcal{L}(D_{\alpha(\omega)}\mathrm{Sine}_1)$ on $\mathcal{M}_p(\mathbb{R})$,
\begin{equation}
\begin{gathered}
\mathcal{L}(\xi_L \mid \mathcal{H}_L) \Longrightarrow \Pi,\\
\mathcal{L}(\widetilde{\xi}_L \mid \mathcal{H}_L) \Longrightarrow (D_\alpha)_\#\Pi
\end{gathered}
\label{eq:exact-readout}
\end{equation}
weakly in probability in $\mathcal{P}(\mathcal{M}_p(\mathbb{R}))$ as $L \to \infty$.
\end{proposition}

\begin{proof}
Fix $0\le f\in C_c^\infty(\mathbb R)$, set $\Phi_f(\mu)=\exp(-\langle\mu,f\rangle)$, and write $D_L=\Phi_f(\xi_L)-\mathbb E\Phi_f(\mathrm{Sine}_1)$. For every fixed integrable function $G$ of the disorder,
\begin{equation}
 \|\mathbb E[D_LG\mid\mathcal G_L]\|_1\to 0.\label{eq:cond-L1}
\end{equation}
Indeed, for bounded $G$ depending on a finite set $B$, condition first on $S_L\cup B$ and apply~\eqref{eq:reveal}. Bounded cylinder functions are dense in $L^1$, and $|D_L|\le1$.

\emph{Rank-one variation.} Write $v=V_0$ and $W=V_{\ne0}$. For fixed $W$ the unfolded eigenvalues increase with $v$, and rank-one interlacing gives $X_j^{(L)}(1)\le X_{j+1}^{(L)}(-1)$. Their swept intervals have disjoint interiors. As $e^{-x}$ is 1-Lipschitz for $x\ge0$, the total variation of $D_L(\cdot,W)$ is at most $\int |f'|$. Partition $[-1,1]$ into $m$ equal intervals $I$. Replacing $D_L$ on each by its average $d_{I,L}(W)$ costs at most $\|f'\|_1/m$ in $L^1$, by summing the variations on these intervals.

\emph{Readout densities.} For fixed $W$, either reading is of the form $b/((\lambda v-a')^2+b^2)$ by Schur complementation. For the infinite reading $a'+ib=p_0$ in~\eqref{eq:schur-Q0}; for the finite reading it is $\lambda v-1/R_L(0,0;E+ih_L)$, independent of $v$ and converging almost surely to $p_0$ by Proposition~\ref{prop:local-weight}. Push $1_I(v)\,dv/2$ forward to a density $k_{I,L}(W,q)$ in the reading $q$. Sum half the absolute derivatives of the inverse branches
\[
 v=(a'\pm\sqrt{b/q-b^2})/\lambda,\quad 0<q<1/b,
\]
that belong to $I$. Away from the critical and endpoint values this density converges almost everywhere to the one for $p_0$, denoted by $k_I$. Both have mass $1/m$, so convergence holds in $L^1(d\mathbb P_W\,dq)$ by Scheff\'e's lemma.

\emph{Conditional test.} Test the step approximation against any function of $V_{S_L},Y_L$ bounded by one. Since $0\notin S_L$, integrating in $v$ first and replacing $k_{I,L}$ by $k_I$ gives, uniformly in the test for fixed $m$,
\begin{align*}
\|\mathbb E[D_L\mid\mathcal H_L]\|_1
&\le \|f'\|_1/m+o(1)\\
&\quad+\sum_I\int \|\mathbb E[d_{I,L} k_I(W,q)\mid\mathcal G_L]\|_1\,dq.
\end{align*}
The inner conditional expectation equals $m\,\mathbb E[D_L 1_I(v) k_I(W,q)\mid\mathcal G_L]$. For almost every $q$ this tends to zero in $L^1$ by~\eqref{eq:cond-L1}. The norm is dominated by $\mathbb E k_I(W,q)$, integrable in $q$. Let $L\to\infty$ and then $m\to\infty$.

Take a countable dense family of such tests on compact supports, including small rational multiples of smooth cutoffs equal to one on each integer window. From any subsequence extract one with almost-sure convergence of all conditional Laplace tests. The cutoffs give tightness: for a count $N$ in the window and cutoff $g$, the conditional tail above $r$ is at most $(1-\mathbb E[\Phi_{tg}(\xi_L)\mid\mathcal H_L])/(1-e^{-tr})$; take $t$ small, then $r$ large. Uniqueness of the Laplace functional gives the first limit. For the second, $\beta_L=Y_L/(\pi\rho_\lambda(E))$ is observed and tends to $\alpha$ almost surely, while $\mathbb E[1\wedge |\alpha_L-\beta_L|\mid\mathcal H_L]\to0$ in $L^1$. Passing to a further subsequence gives almost-sure convergence of this error. The conditional joint law therefore has limiting second marginal $\delta_\alpha$ and the dilation argument of Theorem~\ref{thm:local-unfolding} applies. This proves both limits in probability, over typical readings.
\end{proof}

\subsection{Joint limit with shrinking-filter wavepackets}

In Ref.~\cite[Sec.~III, Pt7, Eq.~(Pt9)]{Wen37}, the exact same sample weight $Q_0(E)/\pi$ multiplies the real-time diffusive wavepacket prepared at the origin with a shrinking energy filter. For arbitrary deterministic sequences $E_L \to E \in J$, $\delta_L \downarrow 0$, and $T_L \to \infty$ with $T_L\delta_L \to \infty$ (with $T_L, \delta_L$ unconstrained relative to $L$), let $F \in C_c^\infty(\mathbb{R})$, $F_L(e) := F((e - E_L)/\delta_L)$, $\psi_L := F_L(H_\lambda)\delta_0$, and $f_1,\dots,f_r \in C_b(\mathbb{R}^3;\mathbb R)$, and set
\begin{equation}
W_L^{(k)} := \frac{1}{\delta_L}\sum_{x \in \mathbb{Z}^3} f_k(x/\sqrt{T_L})\,\big|\big(e^{-iT_L H_\lambda}\psi_L\big)(x)\big|^2
\label{eq:WL-pt9}
\end{equation}
for $k = 1,\dots,r$. By Ref.~\cite[Eq.~(Pt9)]{Wen37}, each $W_L^{(k)}$ converges in $L^1(\mathbb{P})$ (hence in probability) to
\begin{equation}
W_\infty^{(k)} := \frac{Q_0(E)}{\pi}\,\|F\|_2^2 \int_{\mathbb{R}^3} f_k\,d\mathcal{N}(0, 2D(E)I_3).
\label{eq:Winf-pt9}
\end{equation}

\begin{theorem}[Joint limit with wavepackets]\label{thm:joint-pt9}
Assume the inputs of Remark~\ref{rem:inputs} and fix sufficiently small $\lambda > 0$, $E \in J$, and $a \in (0,1)$. For arbitrary deterministic $E_L \to E$, $\delta_L \downarrow 0$, $T_L \to \infty$ with $T_L\delta_L \to \infty$, $F \in C_c^\infty(\mathbb{R})$, and $f_1,\dots,f_r \in C_b(\mathbb{R}^3;\mathbb R)$,
\begin{equation}
\begin{gathered}
\big(\xi_L,\, Q_{0,L}(E),\, W_L^{(1)},\dots,W_L^{(r)}\big)\\
\Longrightarrow \big(\mathrm{Sine}_1,\, Q_0(E),\, W_\infty^{(1)},\dots,W_\infty^{(r)}\big)
\end{gathered}
\label{eq:joint-pt9}
\end{equation}
jointly in law in $\mathcal{M}_p(\mathbb{R}) \times \mathbb{R}^{r+1}$, with $\mathrm{Sine}_1 \perp\!\!\!\perp Q_0(E)$.
\end{theorem}

\begin{proof}
By Proposition~\ref{prop:local-weight}(ii) and Ref.~\cite[Eq.~(Pt9)]{Wen37}, the vector $W_L := (Q_{0,L}(E), W_L^{(1)},\dots,W_L^{(r)})$ converges in $L^1(\mathbb{P})$, hence in probability, to the $\mathcal{F}_{\mathbb{Z}^3}$-measurable vector $W := (Q_0(E), W_\infty^{(1)},\dots,W_\infty^{(r)})$. Theorem~\ref{thm:transfer}(ii) (finite-cylinder approximation, Lemma~\ref{lem:GP}, and Slutsky's theorem) directly yields~\eqref{eq:joint-pt9} with $\mathrm{Sine}_1 \perp\!\!\!\perp Q_0(E)$.
\end{proof}

Both $\rho_{0,L}(E)$ and $W_L^{(k)}$ thus resolve the identical random amplitude $Q_0(E)/\pi$, while the normalized wavepacket spread measures $D(E)$ and calibrates the deterministic unfolding density via $\rho_\lambda(E) = \sigma(E)/D(E)$. The independent limit in Theorem~\ref{thm:joint-pt9} concerns $\xi_L$; the locally unfolded process shares its dilation with the packet amplitude.

\section{From the Ensemble Law to a Single Sample}\label{sec:supplement}

\subsection{The comparison at a single volume}

\paragraph{1. Scale separation and auxiliary Gaussian tail (Supplement, Secs.~I--II, Eq.~(1)).}
Bulk universality on a periodic cube of volume $N = L^3$ exploits the separation between the diffusive Thouless scale~\cite{ET72} $L^{-2}$ and the mean level spacing $N^{-1}$. In the inverse Ward form, nonconstant spatial modes pay a cost bounded by $CtL^2$, leaving only one positive mode once $t \ll L^{-2}$. To apply Dyson-type continuation and fourth-moment transport~\cite{YY26} without altering the compactly supported uniform law, Supplement Sec.~II splits $\lambda V_x = P_x + \sqrt{s}\,U_x$ into binary cell centers $P_x$ and shrinking remainders ($s \asymp N^{-\theta}$, $\theta = 10^{-5}$), then forms the moment-matched auxiliary array $H_\tau = H_0 + \operatorname{diag}(P_x + \sqrt{s}Y_x + B_x(\tau))$ on $T - N^{-0.9} \le \tau \le T = rs$ (Supplement, Eq.~(1)). The cell centers retain the fixed disorder $\lambda$, while $Y_x + \sqrt{r}Z_x$ matches $M > 40/\theta$ moments of $U_x$ and supplies a fresh all-site Gaussian tail.

\paragraph{2. Multiscale exploration and completed sites (Supplement, Secs.~III--IV, Eqs.~(2)--(6)).}
Supplement Sec.~III adapts the retained-information exploration of~\cite{OAI26} through the digit stages, halting clearings at $j_1 = \lceil C_1\log_4\log N\rceil$ and establishing uniform sweep bounds over reserve fractions $b \in [b_0, 5/8]$ (Supplement, Eq.~(3)); a final sweep consumes $\sqrt{s}Y_x$ to leave a conditional Gaussian tail on the active set $A$ obeying the interface bounds (Supplement, Eq.~(2)). To handle poles of completed-site minors, Supplement Sec.~IV adapts the transfer-rank and BKR amplification of~\cite{YY26,BKR15} to prove the whole-lattice residual bound $\|(H - u)f\|_2 \ge N^{-\epsilon}\|f\|_2$ on polylogarithmic boxes (Supplement, Eq.~(4)), establishing the rank input (Supplement, Eq.~(5)) already at scale $K^{-1/60}$ in $H^U$ and transferring it to $H_\tau$ in operator norm.

\paragraph{3. Continuation, local law, and DOS identification (Supplement, Sec.~V and App.~A, Eqs.~(7)--(14)).}
Conditioned on the stopped history, Supplement Sec.~V.A runs active Brownian continuation down to $h = N^{-1+a}$ ($0 < a < 0.005$, Eqs.~(7)--(8)). Supplement Sec.~V.B lifts active inverses via local rectangular left inverses (Eq.~(9)) across a common energy interval $|u - E| \le 2\Delta$ (Eq.~(10)) and removes artificial damping via Cauchy's formula to obtain the physical local law (Eq.~(11)) with a fluctuating local profile $g_x = R_{\tau,xx}(E+iy_0)$. Because the cell scale $s$ varies with $N$, Supplement App.~A proves a globally truncated rank-one Taylor comparison $|\mathbb{E}O(H_T) - \mathbb{E}O(H^U)| = O(N^{-5})$ (Eq.~(12)) needing no hybrid local law, telescopes the infinite-volume uniform diagonal across dyadic cubes in $L^2(\mathbb{P})$ (Eq.~(13)), and identifies the continuous density $\rho_\lambda(E)$ and moment coefficients $c_T, d_T$ (App.~A.1, Eq.~(14)).

\paragraph{4. Single surviving mode and fourth-order transport (Supplement, App.~B, Eqs.~(15)--(22)).}
Below $L^{-2}$, $F = t|G|^{\circ 2}$ relaxes to the rank-one profile projection $Q = qq^\top/\ell$ while $K = tG^{\circ 2} \to 0$ (Eq.~(15)), accounting explicitly for the non-flat profile $q_x = \Im g_x$. Extracting only the all-site Gaussian trace $\zeta = N^{-1}\sum_x B_x(\tau)$ gives fixed-energy narrow compression (Eq.~(18)) without energy averaging. A fourth-power flow then gives relative accuracy $(Nh)^{-2}V(P_h) \le N^{-\gamma(a)}$ for the centered eigenfunction tensor $\mathcal{D}_4 = \mathcal{T} - c_N\mathcal{W}$ (Eqs.~(19)--(20)), which backward characteristic transport and dyadic shell bookkeeping on the all-site interval upgrade to absolute accuracy $\mathbb{E}V(P_{N^{-1+e_*}}) \le N^{-\gamma}$ (App.~B.3, Eqs.~(21)--(22)).

\paragraph{5. Deformed GOE reduction and return to $H^U$ (Supplement, Apps.~C--D, Eqs.~(22a)--(23)).}
At the final increment $t = N^{-1+\delta_1}$, Schur complement inertia isolates the microscopic window $P_{N^{-1+e_*}}$ within $o(N^{-1})$ (Eq.~(22a)). Absolute tensor accuracy couples $P\Xi P$ in total variation to $\sqrt{c_N t/N}(\sqrt{n}O_n + Z_0 I_n)$, where Landon--Sosoe--Yau~\cite{LSY19} and Valk\'o--Vir\'ag~\cite{VV09} yield $\mathrm{Sine}_1$ for $H_T$ with $c_N$ and $Z_0$ cancelling in the deformed density (Eq.~(23)). Supplement App.~D applies the Taylor comparison (Eq.~(12)) to Laplace functionals of microscopic Poisson sums to return to $H^U$, and uses Deift--Gioev~\cite{DG05} and iterated interlacing to establish the pair density $\rho_2(u) = \pi^2 u/6 + O(u^2)$ and the factorial bound~\eqref{eq:factorial-bound}.

\subsection{Comparison with existing literature}

\begin{itemize}
\item \emph{Goel~\cite{GoelLevels,GoelWaves}.} Reference~\cite{GoelLevels} gives the fixed-energy GOE law on the larger window $I_3$ and treats gaps. Theorem~1.1(ii) of Ref.~\cite{GoelWaves} gives joint convergence with the disorder and conditionally Gaussian eigenfunction marks; the origin variance there is our $\alpha$. Joint convergence with the fixed environment also gives the product limit with the packet by approximation and~(Pt9) of Ref.~\cite{Wen37}. Either unmarked marginal theorem can serve as an input to Theorem~\ref{thm:transfer}. We use the coupling across sizes to obtain almost-sure empirical laws. Conditioning on the exact local reading requires the additional rank-one argument in Sec.~\ref{sec:local}.
\item \emph{Yang and Yin~\cite{YYfinite,YY26}.} For general finite-moment potentials, Ref.~\cite[Theorem~2.4]{YYfinite} proves fixed-energy GOE statistics in a different regime where the disorder decreases as the cube grows. Ref.~\cite{YY26} is the December~16, 2026 Gaussian Anderson draft (marked proposed, with verification in progress) whose intermediate continuation, tensor-transport, and comparison estimates enter the Supplement conditionally (Remark~\ref{rem:inputs}).
\item \emph{Klopp~\cite{Klopp11} and Minami~\cite{Min96}.} In the localized regime, Minami~\cite{Min96} proved Poisson local level statistics in law, and Klopp~\cite[Theorem~0.1]{Klopp11} proved almost-sure Poisson ergodicity by averaging over energy in a single large box. Theorem~\ref{thm:single-goe} addresses the delocalized weak-disorder phase ($\mathrm{Sine}_1$ universality class of Dyson Brownian motion~\cite{EY17,LSY19}) at a fixed energy $E$, averaging across nested cube sizes $L$ instead of energy.
\item \emph{Galicza and Pete~\cite{GP20}.} The $L^2$ projection bound~\eqref{eq:GP} in Lemma~\ref{lem:GP} is Theorem~1.1 of Galicza and Pete~\cite{GP20}. Here we apply it to couple torus-invariant observables across nested scales, deriving $O((L/M)^{d/2})$ covariance decay, stable convergence, and almost-sure empirical laws (including unbounded nonnegative counts).
\item \emph{Prior Zenodo versions~\cite{WenOverview,Wen37,WenLevelNote}.} Ref.~\cite{WenOverview} (v2.0.0) summarized the periodic-cube comparison developed in Ref.~\cite{WenLevelNote} (v3.7.0, Zenodo 25865918, reprinted here as the Supplement). The v3.7.0 main text~\cite{Wen37} of Zenodo 25865918 supplies the pointwise local density $Q_0(E)/\pi$, Einstein relation $\sigma = nD$ (Eq.~(Pt1)), and shrinking-filter wavepacket law (Eq.~(Pt9)).
\end{itemize}

\begin{acknowledgments}
We thank the Supercomputing Center of the University of Science and Technology of China for providing numerical computing services and AI infrastructure. The \href{https://zenodo.org/records/25890111/files/Supplement.pdf}{Supplement} and \href{https://doi.org/10.5281/zenodo.25890111}{full source archive} are available on Zenodo. This work is part of the \href{https://github.com/jiaxu-wen/Torchbearer}{Torchbearer project}~\cite{TorchbearerWen2026}.

\emph{AI disclosure.}---GPT-6.3 Astra contributed to all mathematical and physical derivations. Gemini 4 Neon contributed to writing the manuscript.
\end{acknowledgments}

\end{document}